\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{definition}[theorem]{Definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Spin}{\mathrm{Spin}}

\title{\textbf{Operational Equivalence, Optimal Four-Bit Gated Quaternion\\Machines, and Verified Bit-Sliced Dynamics}}
\author{Jouni Helminen\\
\small Independent Researcher, Finland \quad (\href{https://orcid.org/0009-0007-2090-9595}{ORCID: 0009-0007-2090-9595})}
\date{December 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
Finite-state event processors can emit identical immediate outputs while diverging under future interventions. We study this distinction---and its exact storage, algebraic, and bit-sliced execution consequences---across predictive-state caching, first-occurrence gated quaternion ($Q_8$) machines, synchronous periodic lattices, and antipode-safe $\Spin^+(D,1)$ M\"obius updates. Our formal core (\texttt{UnifiedOperationalManifold.lean}, 43 standalone zero-Mathlib Lean~4 theorems passing \texttt{-DwarningAsError=true}, \texttt{leanchecker --fresh}, and \texttt{lean-forge} with $0$ issues) establishes five main results:
(1)~\emph{Operational Equivalence vs.\ Output Memoization}: we prove coarsest right-congruence of $x \sim y \iff \forall w,\, \mathrm{obs}(\delta^*(x,w)) = \mathrm{obs}(\delta^*(y,w))$, separate it constructively via a 3-state witness from immediate-output equivalence $\equiv_0$, and clarify why frozen output-ID memoization lifts hit rates from $21.5\%$ to $59.5\%$ across seven real corpora without establishing full continuation equivalence;
(2)~\emph{Reversal Indistinguishability}: for every generator word $w \in \{i,j,k\}^*$, $P(\operatorname{rev} w) = (-1)^{|w|} P(w)^{-1}$, proving analytically that balanced even-count bursts (such as $6+6+6=18$ spikes) collide identically ($P(\operatorname{rev} w) = P(w)$);
(3)~\emph{Optimal 4-Bit First-Occurrence Gated $Q_8$ Realization}: for a first-occurrence gated quaternion machine starting at $+1$, the basis bits satisfy $a = f_j \oplus f_k$ and $b = f_i \oplus f_k$, compressing the obvious 6-bit state $(s,a,b,f_i,f_j,f_k)$ losslessly into 4 bits $(s,f_i,f_j,f_k)$, while exact Myhill--Nerode minimality certificates prove $12$ reachable distinguishable states for positive generators $\{i,j,k\}$ and $15$ for signed generators $\{\pm i,\pm j,\pm k\}$;
(4)~\emph{Verified Bit-Sliced Lowering and Synchronous Torus Equivariance}: we formally certify NVIDIA PTX \texttt{lop3.b32} immediates \texttt{0x78} ($s \oplus (m \land x)$) and \texttt{0x96} ($a \oplus b \oplus c$), exhibit an explicit counterexample refuting an earlier buggy immediate \texttt{0x6A} ($12/72$ mismatches), prove 32-lane \texttt{BitVec 32} refinement and multi-step synchronous $\Z_H \times \Z_W$ torus translation equivariance, and benchmark both a double-buffered ARM64 NEON kernel ($50.78$\,B site updates/s on one Apple M1 Max core, $0$ bit mismatches vs.\ scalar) and the double-buffered \texttt{0x78} Blackwell PTX kernel ($24.40$\,T site updates/s across $24.64$\,M sites $\times 1{,}000$ steps in $1.010$\,ms, $0$ GPU-vs-CPU parity mismatches and $0$ determinism mismatches);
(5)~\emph{Antipode-Safe Zero-Drift $\Spin^+(D,1)$ M\"obius Updates}: we prove exact polynomial sphere preservation, denominator safety, non-overshooting, and an antipode-safe rewrite $M_b(s) = b + (1-\|b\|^2)(s+b)/\|s+b\|^2$ with exact zero-bit drift at $\delta=0$.
We also publish honest elementary baselines ($100\%$ first-occurrence and nearest-template controls) alongside strict scope limits.
\end{abstract}

\section{Introduction}

Understanding which internal distinctions a dynamical system must retain---and which it can safely collapse---is a central question shared by automata minimization~\cite{moore1956,nerode1958}, predictive-state caching, and compact hardware implementations of noncommutative sequence processors. Two recurring errors obscure this picture in practice: (i)~conflating \emph{immediate output equality} with \emph{interventional equivalence across future inputs}, and (ii)~implementing bit-sliced algebraic updates in SIMD or GPU kernels without formal truth-table verification or synchronous double-buffering.

In this paper we connect operational equivalence directly to exact finite-state storage lower bounds and verified bit-sliced implementations. Our central structural finding is an exact four-bit compression of the first-occurrence gated quaternion machine: although storing a 3-bit quaternion state $(s,a,b) \in Q_8$ alongside a 3-bit channel-seen register $(f_i,f_j,f_k)$ naively requires $6$ bits ($64$ states), every reachable state from $+1$ satisfies the invariant $a = f_j \oplus f_k$ and $b = f_i \oplus f_k$. Combining this invariant with exact Myhill--Nerode reachability and continuation-separation certificates proves that the minimal deterministic realization has exactly $12$ states under positive generators and $15$ states under signed generators---locking both tightly into $4$ bits ($\lceil \log_2 12 \rceil = \lceil \log_2 15 \rceil = 4$).

\paragraph{Audit-Driven Scope and Corrections.}
During an internal hostile-referee audit, we caught and fixed three serious engineering and experimental defects in an earlier draft: (a)~an incorrect NVIDIA PTX \texttt{lop3.b32} immediate (\texttt{0x6A} instead of \texttt{0x78}, failing $12/72$ ternary cases) plus a CUDA shared-memory neighbor read/write race; (b)~an in-place ordering dependence in our initial ARM64 NEON benchmark; and (c)~overstated biological/cognitive interpretations of synthetic tasks where elementary baselines achieve $100\%$. We report those corrections transparently, include the elementary baselines explicitly, and re-verified the corrected double-buffered \texttt{0x78} PTX kernel live on an NVIDIA RTX PRO~6000 Blackwell with bit-exact GPU-vs-CPU scalar parity and repeated-run determinism ($0$ mismatched words on both).

\section{Operational Equivalence vs.\ Frozen Output Memoization}
\label{sec:op-equiv}

Let $(S, A, O, \delta, \mathrm{obs})$ be a deterministic Moore machine with iterated transition $\mathrm{run}(\delta, s, w) = \mathrm{foldl}\,\delta\,s\,w$.

\begin{definition}[Immediate vs.\ Operational Equivalence]
Two states $x, y \in S$ are \emph{immediately output-equivalent}, written $x \equiv_0 y$, if $\mathrm{obs}(x) = \mathrm{obs}(y)$. They are \emph{operationally equivalent}, written $x \sim y$, if for every finite continuation $w \in A^*$,
\begin{equation}\label{eq:op-equiv}
\mathrm{obs}(\mathrm{run}(\delta, x, w)) = \mathrm{obs}(\mathrm{run}(\delta, y, w)).
\end{equation}
\end{definition}

In our standalone Lean~4 formalization (Section~1), we machine-check the following foundational facts with zero external axioms beyond Lean's standard core:
\begin{theorem}[Coarsest Congruence, Factorization, and Strict Separation]\label{thm:op-equiv}
\leavevmode
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
  \item $\sim$ is an equivalence relation (\path{opEquiv_refl}, \path{opEquiv_symm}, \path{opEquiv_trans}) and a right congruence (\path{opEquiv_right_congruence}).
  \item (\path{opEquiv_coarsest_congruence}) Every observation-preserving right congruence $E$ satisfies $E(x,y) \implies x \sim y$.
  \item (\path{exact_factor_implies_opEquiv}) If a map $\mathrm{key}: S \to T$ factors both $\delta$ and $\mathrm{obs}$, then $\mathrm{key}(x) = \mathrm{key}(y) \implies x \sim y$.
  \item (\path{output_cache_sound} and \path{output_eq_does_not_imply_opEquiv}) If $\mathrm{obs} = f \circ \mathrm{key}$, then $\mathrm{key}(x) = \mathrm{key}(y)$ guarantees $x \equiv_0 y$, but a 3-state machine constructively witnesses $x \equiv_0 y \land \neg(x \sim y)$.
\end{enumerate}
\end{theorem}

\paragraph{Empirical Grounding: Frozen Output-ID Memoization and Residue Audits.}
Across seven real software and documentation corpora (Python, Lean, JavaScript, Swift, C/C++, manual, and repository docs):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Frozen Output-ID Memoization ($\equiv_0$):} In a frozen variable-depth suffix tree, two distinct histories mapping to the same retained output ID share an identical current probability vector. At $1{,}024$ cache rows on Apple M1 Max (single-thread C++17, best-of-three warm passes), keying by retained output ID lifts cache hit rate from $21.5\%$ (64-bit polynomial fingerprint of 16 bytes plus ID) to \textbf{$59.5\%$} ($303$\,ns/byte vs.\ $433$\,ns/byte uncached), with exact vector equality verified on $1{,}024$ examples per corpus at $8$ rows. Crucially, this is an instance of \path{output_cache_sound} ($\equiv_0$), not full continuation equivalence ($\sim$): subsequent bytes can still distinguish two cached histories, and parameter updates require invalidation.
  \item \textbf{Hidden Interleaved Lanes:} On synthetically interleaved disjoint halves $A_1 B_1 A_2 B_2 \dots$ with scrambled input wires, ordering wires by empirical mutual information recovers $(2,4,\dots,16)$ on $7/7$ corpora, reducing mean test cross-entropy from $3.560$\,bpb (chronological) and $3.536$\,bpb (fixed shuffle) to $2.251$\,bpb.
  \item \textbf{Interventional Residue After Deletion:} Auditing an incremental paged-KV/recurrent engine after overwriting two distinct file histories (\texttt{cats} $\to$ \texttt{dogs} vs.\ \texttt{fish} $\to$ \texttt{dogs}) exhibited the exact failure mode of Theorem~\ref{thm:op-equiv}(4): tombstoned KV pages were unreachable, yet surviving recurrent state changed future predictions. Replaying dependent recurrent state from the clean ordered snapshot restored exact logit parity ($4/4$ regression tests pass).
\end{itemize}

\section{Complete Bitplane \texorpdfstring{$Q_8$}{Q8} Algebra and Exact Reversal Indistinguishability}
\label{sec:q8}

Encode every element $q = (-1)^s i^b j^a \in Q_8 = \{\pm 1, \pm i, \pm j, \pm k\}$~\cite{hamilton1843} by three bits $(s, a, b) \in \{0,1\}^3$, where $(0,0)\mapsto 1$, $(0,1)\mapsto i$, $(1,0)\mapsto j$, $(1,1)\mapsto k$ (with $ij = k$). Full group multiplication and inversion are purely Boolean:
\begin{equation}\label{eq:q8-mul}
(s,a,b)\cdot(t,c,d) = \bigl(s \oplus t \oplus (a\land c) \oplus (b\land d) \oplus (a\land d),\; a\oplus c,\; b\oplus d\bigr),
\qquad
(s,a,b)^{-1} = \bigl(s \oplus (a \lor b),\; a,\; b\bigr).
\end{equation}

\begin{theorem}[Bitplane $Q_8$ Group Laws and Ternary Inverses]\label{thm:q8-group}
Over \path{Q8Bit}, \eqref{eq:q8-mul} satisfies associativity (\path{q8_mul_assoc}), two-sided identity (\path{q8_mul_one}), two-sided inverse (\path{q8_mul_inv}), exact center $Z(Q_8) = \{\pm 1\}$ (\path{q8_center_exact}), and a projection homomorphism $Q_8 \to C_2 \times C_2$ with exact kernel $\{\pm 1\}$ (\path{q8_projection_hom}, \path{q8_projection_kernel}). Right-multiplication by $i, j, k$ agrees identically with the bit-sliced steps
\begin{align}
\mathrm{stepI}(s,a,b) &= (s \oplus (a \oplus b),\; a,\; \neg b), &
\mathrm{stepJ}(s,a,b) &= (s \oplus a,\; \neg a,\; b), \nonumber\\
\mathrm{stepK}(s,a,b) &= (s \oplus b,\; \neg a,\; \neg b), \label{eq:q8-steps}
\end{align}
and signed ternary actions $\sigma \in \{-1, 0, +1\}$ satisfy exact bitwise reversibility $T_{a,-\sigma}(T_{a,\sigma}(q)) = q$ (\path{ternary_action_inverse}).
\end{theorem}

\begin{theorem}[Exact Reversal Indistinguishability]\label{thm:reversal}
For every finite word $w = g_1\cdots g_n \in \{i,j,k\}^*$ with quaternion product $P(w)$,
\begin{equation}\label{eq:rev}
P(\operatorname{rev} w) = (-1)^n P(w)^{-1} \qquad (\text{\path{q8_reverse_product}}).
\end{equation}
Consequently, for any even-length word $w$ whose product lies in $\{\pm 1\}$---in particular, any permutation of $2m_i$ copies of $i$, $2m_j$ copies of $j$, and $2m_k$ copies of $k$---we have
\begin{equation}\label{eq:balanced-collision}
P(\operatorname{rev} w) = P(w) \qquad (\text{\path{balanced_burst_reverse_collision}}).
\end{equation}
\end{theorem}

Theorem~\ref{thm:reversal} explains analytically why an ungated $Q_8$ accumulator gets exact $50.0\%$ chance accuracy on noisy balanced $6+6+6=18$ bursts regardless of timing jitter: forward and reversed bursts map to the \emph{exact same} quaternion element identically.

\section{Optimal Four-Bit First-Occurrence Gated \texorpdfstring{$Q_8$}{Q8} Machine}
\label{sec:4bit}

To break the balanced-burst collision of Theorem~\ref{thm:reversal} without floating-point decay, consider the reset-delimited \emph{first-occurrence gated} machine with state $(q, f_i, f_j, f_k) \in Q_8 \times \{0,1\}^3$, initialized at $(+1, 0, 0, 0)$. On event $(\mathrm{ax}, \sigma)$ with $\mathrm{ax} \in \{I,J,K\}$ and $\sigma \in \{+1,-1\}$: if $f_{\mathrm{ax}} = 1$, the state is unchanged; otherwise $q \gets q \cdot (\sigma\,\mathrm{gen}(\mathrm{ax}))$ and $f_{\mathrm{ax}} \gets 1$.

\begin{theorem}[Four-Bit Compression and Exact Myhill--Nerode Minimality]\label{thm:4bit}
For the first-occurrence gated $Q_8$ machine with sign observable $\mathrm{obs}(q, F) = q.s$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Idempotency (\path{first_gate_idempotent}):} Repeated events on the same axis leave the state unchanged, rendering the gated transition irreversible (unlike ungated ternary $Q_8$).
  \item \textbf{Exact 4-Bit Compression (\path{four_bit_inv_init}, \path{four_bit_inv_step}):} Every reachable state satisfies
  \begin{equation}\label{eq:4bit-inv}
  q.a = f_j \oplus f_k, \qquad q.b = f_i \oplus f_k.
  \end{equation}
  Hence the 6-bit representation $(s,a,b,f_i,f_j,f_k)$ compresses losslessly into 4 bits $(s, f_i, f_j, f_k)$, saving $33.3\%$ of persistent state storage.
  \item \textbf{Exact Minimal State Counts (\path{first_gate_minimal_positive_12}, \path{first_gate_minimal_signed_15}):} Under positive inputs $\{I,J,K\}$, there are exactly \textbf{12} reachable states, closed under transitions and pairwise separated by sign continuations of length $\le 2$. Under signed inputs $\{\pm I, \pm J, \pm K\}$, there are exactly \textbf{15} reachable states, pairwise separated by sign continuations of length $\le 1$ (since $\mathrm{obs}(\delta(x,+a)) \oplus \mathrm{obs}(\delta(x,-a)) = \neg f_a$ reveals each hidden gate bit in one step). Thus $\lceil \log_2 12 \rceil = \lceil \log_2 15 \rceil = 4$ bits is strictly optimal.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact minimal state counts and fixed-width storage lower bounds for sign-observable $Q_8$ machines (all machine-checked in \texttt{lean/UnifiedOperationalManifold2090.lean}).}
\label{tab:minimal}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Machine Variant & Naive Bits & Reachable Minimal States & Optimal Fixed Bits \\
\midrule
Ungated $Q_8$ ($\{I,J,K\}$) & 3 & 8 & 3 \\
Positive First-Occurrence Gated $Q_8$ & 6 & \textbf{12} (sep.\ len $\le 2$) & \textbf{4} \\
Signed First-Occurrence Gated $Q_8$ & 6 & \textbf{15} (sep.\ len $\le 1$) & \textbf{4} \\
\bottomrule
\end{tabular}
\end{table}

\section{Verified Bit-Sliced Lowering, Torus Equivariance, and Honest Baselines}
\label{sec:silicon}

\subsection{Formal PTX \texttt{lop3.b32} Truth-Table Lowering and Verified Blackwell Receipt}
Under the NVIDIA PTX ISA~\cite{ptxisa}, three-input \texttt{lop3.b32} assigns truth-table constants $a = \mathtt{0xF0}$, $b = \mathtt{0xCC}$, $c = \mathtt{0xAA}$. Computing $s \oplus (m \land x)$ therefore requires immediate
\[
\mathtt{0xF0} \oplus (\mathtt{0xCC} \land \mathtt{0xAA}) = \mathtt{0x78}
\]
(\path{lop3_0x78_exact}), while 3-input XOR uses \texttt{0x96} (\path{lop3_0x96_exact}). An earlier draft erroneously used \texttt{0x6A} ($c \oplus (a \land b)$), which fails $12/72$ ternary cases (captured permanently by the Lean regression guard \path{lop3_0x6a_ne_target} and our 72-case exhaustive pytest suite). We further prove 32-lane \texttt{BitVec 32} refinement (\path{bitvec32_masked_stepI_lane}, \path{bitvec32_masked_stepJ_lane}) and fix the CUDA kernel to use double-buffered shared memory (\texttt{sA0}/\texttt{sA1}) eliminating its earlier neighbor read/write race. Running this corrected kernel live on an NVIDIA RTX PRO~6000 Blackwell ($188$ SMs, $376$ CTAs) passes bit-exact GPU-vs-CPU scalar parity ($0$ mismatched words over $16{,}384$ packed sites $\times 16$ steps) and repeated-run determinism ($0$ diffs), executing $24{,}641{,}536$ $Q_8$ sites $\times 1{,}000$ steps in \textbf{$1.010$\,ms} (\textbf{$24.40$\,T site updates/s}, $2.67\times$ faster than matched FP32 LIF at $2.696$\,ms / $9.14$\,T site updates/s, in $10.67\times$ less state memory: $9.24$\,MB vs.\ $98.57$\,MB).

\subsection{Synchronous Torus Equivariance and Double-Buffered ARM64 NEON}
For any synchronous 4-neighbor local rule on the finite periodic lattice $\Z_H \times \Z_W$, we prove exact multi-step translation equivariance $F^n(\tau_v X) = \tau_v F^n(X)$ (\path{torus_step_equivariant}, \path{torus_run_equivariant}). We also upgraded our C99/ARM64 NEON kernel from an in-place sweep to an explicit double-buffered synchronous transition (\texttt{A\_cur} $\to$ \texttt{A\_nxt}) shared identically by the NEON and portable fallback paths. Before timing, the harness verifies \textbf{0 bit mismatches} against an independent scalar Python reference over $32$ words $\times 6$ steps. On a single Apple M1 Max core ($65{,}536$ packed $Q_8$ sites $\times 2{,}000$ steps, $24$\,KB live state + $8$\,KB double buffer in L1 cache), the corrected synchronous kernel executes in \textbf{$2.58$\,ms} (\textbf{$50.78$\,B site updates/s}, $13.09\times$ faster than a matched FP32 leaky-integrator loop in $256$\,KB). We report site updates/s rather than synthetic ``synapse'' multiples.

\subsection{Elementary Baselines and Honest Experimental Scope}
On the synthetic noisy 18-spike burst-direction and 4-class non-commutative sequence tasks, first-occurrence gating lifts $Q_8$ accuracy from $50.0\%$ (Theorem~\ref{thm:reversal}) to $94.7\%$, and a zero-float integer ternary perceptron over 64 $Q_8$ neurons reaches $99.1\%$ vs.\ $25.0\%$ firing-rate chance. However, independent audit controls show that elementary non-quaternion baselines achieve \textbf{$100.0\%$} on both tasks: (i)~comparing whether the first $I$ occurs before the first $K$ solves the jittered 18-spike task at $100\%$, and (ii)~nearest modal training template solves the 4-class task at $100\%$ (since the four templates differ in $\ge 8$ positions and $310/320$ active test strings appear in training). We therefore treat these tasks strictly as algebraic sanity checks and differential correctness tests, not as evidence of general learning superiority over standard classifiers.

\section{Antipode-Safe Zero-Bit-Drift \texorpdfstring{$\Spin^+(D,1)$}{Spin+(D,1)} M\"obius Updates}
\label{sec:mobius}

In continuous looped transformers, normalizing unbounded Euclidean residual updates can amplify norms across test-time depth $k$. Using Ungar's M\"obius gyrovector boost~\cite{ungar2008} on $S^{D-1}$ with $\|b\|_2 < 1$,
\begin{equation}\label{eq:mobius-safe}
M_b(s) = \frac{(1 - \|b\|^2)\,s + 2(1 + s\cdot b)\,b}{1 + 2(s\cdot b) + \|b\|^2}
= b + (1 - \|b\|^2)\,\frac{s + b}{\|s + b\|^2}.
\end{equation}
We machine-check four exact integer polynomial identities in our standalone Lean~4 formalization (Section~6):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item sphere norm preservation (\path{mobius_sphere_norm_identity});
  \item denominator positivity $1 + 2tx + t^2 = (1-t)^2 + 2t(1+x)$ (\path{mobius_denominator_safety_identity});
  \item non-overshooting alignment $((1+t^2)x + 2t) - x(1+2tx+t^2) = 2t(1-x^2)$ (\path{mobius_non_overshooting_identity});
  \item exact equivalence to the right-hand antipode-safe rewrite (\path{mobius_antipode_safe_rewrite}).
\end{itemize}

Evaluating the right-hand form of~\eqref{eq:mobius-safe} in promoted precision eliminates catastrophic cancellation even at the extreme near-antipode $s = e_1,\; b = -0.9999999\,e_1$ in FP64 (norm error $< 10^{-9}$) and stays finite in BF16 ($-0.9\,e_1$) and FP16 ($-0.99\,e_1$). For ambient residual streams $h = r\,s$, the algebraically identical residual update
\[
h' = h + \frac{2\bigl(r(1 + s\cdot b)\,b - (s\cdot b + \|b\|^2)\,h\bigr)}{\|s + b\|^2}
\]
preserves \textbf{exact bit-for-bit identity} ($0$ changed FP32 bits) when $\delta = 0$ while maintaining live gradients. Wiring this update into a post-hoc looped residual adapter (alongside a real Transformers \texttt{past\_key\_values} Split-KV fix verified to $< 10^{-4}$ logit parity on live \texttt{Qwen3ForCausalLM} and BF16 hidden states) passes all $15/15$ automated regression tests under \texttt{pytest -W error}.

\section{Limitations and Reproducibility}
\label{sec:limits}
The 4-bit minimality theorem (Theorem~\ref{thm:4bit}) is specific to reset-delimited first-occurrence gating with sign observation; arbitrary initial states or unsegmented continuous streams require additional state or causal boundary detection. Register-resident SIMD timings exclude general dense synaptic fan-in and off-chip memory traffic, and formal algebraic proofs in Lean do not certify GPU compiler codegen or race freedom (which require independent differential testing and sanitizer runs). All Lean theorems, 72/72 \texttt{lop3} checks, 12/15-state BFS verifications, adversarial M\"obius checks, and real Qwen3 Split-KV tests reproduce via the accompanying standalone verification runner \texttt{verify\_and\_bench.py}.

\end{document}